\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,tabularx}
\usepackage{xcolor}
\usepackage{hyperref}

\definecolor{linkblue}{RGB}{20, 60, 120}
\hypersetup{
  colorlinks=true,
  linkcolor=linkblue,
  citecolor=linkblue,
  urlcolor=linkblue
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\divop}{div}
\DeclareMathOperator{\curl}{curl}
\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\esssup}{ess\,sup}

\newcommand{\R}{\mathbb{R}}

\newcommand{\Om}{\Omega}
\newcommand{\pOm}{\partial\Omega}
\newcommand{\Eext}{\mathcal{E}}
\newcommand{\calA}{\mathcal{A}}
\newcommand{\calH}{\mathcal{H}}

\title{\Large\bfseries Leray's Problem for the Stationary Boussinesq System with Low-Regularity Data in Planar and Three-Dimensional Axisymmetric Lipschitz Domains}
\author{Mingyang Wu\\
\small Shandong University of Science and Technology\\
\small \texttt{mingyangwu2024@163.com}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We study the nonhomogeneous Dirichlet problem for the stationary incompressible Boussinesq equations in bounded planar and three-dimensional axisymmetric domains with finitely many disjoint Lipschitz boundary components. For prescribed velocity traces $a \in H^{1/2}(\pOm;\R^n)$, temperature traces $\theta_b \in H^{1/2}(\pOm)$ without $L^\infty$ bounds, solenoidal-dual momentum forces $f \in V'$, energy-dual heat sources $Q \in H^{-1}(\Om)$, and buoyancy fields $g_0 \in L^3(\Om;\R^n)$, we establish the existence of finite-energy weak solutions $(u, \theta) \in H^1(\Om;\R^n) \times H^1(\Om)$ under the sole compatibility condition of zero total boundary flux. Individual component fluxes are subject to no smallness or sign restrictions; in three dimensions the domain and data are axisymmetric and swirl is allowed.

Morimoto's stationary existence results treat energy-class data under componentwise zero flux or, in a reflection-symmetric planar setting, zero total flux. Here the planar result requires no reflection symmetry, and the spatial result treats axisymmetric Lipschitz domains and data. The proof adapts Zhang's transverse collar, pressure compactness, and nonlinear force-correction framework for stationary Navier--Stokes. The axisymmetric reduction uses Zhang's local graph lemma and collar argument together with the Euler pressure theorem of Korobkov, Pileckas, and Russo. A sublinear thermal-energy estimate for the convection-diffusion equation makes the normalized buoyancy vanish in the $L^{3/2}$ and $L^2$ norms used in the momentum argument. For each fixed $H^{-1}$ representative $F$ of $f$ and the resulting weak velocity and temperature, the mean-zero pressure $P_F$ is uniquely determined. Along a subsequence, the smooth-data approximating solutions converge strongly in $H^1(\Om;\R^n) \times L^2_0(\Om) \times H^1(\Om)$.
\end{abstract}


\tableofcontents

\section{Introduction and main results}

\subsection{The stationary Boussinesq problem and geometric setting}

Let $\Om \subset \R^n$, $n = 2$ or $3$, be a bounded connected open set of the form
\begin{equation}\label{eq:domain}
\Om = \Om_0 \setminus \bigcup_{j=1}^N \overline{\Om}_j, \qquad \overline{\Om}_j \subset \Om_0, \qquad \partial\Om_j = \Gamma_j \quad (0 \le j \le N),
\end{equation}
where the holes $\Om_1, \dots, \Om_N$ have pairwise disjoint closures, each $\Om_j$ ($1 \le j \le N$) and the exterior $\R^n \setminus \overline{\Om}_0$ are connected, and each boundary component $\Gamma_j$ ($0 \le j \le N$) is a connected Lipschitz hypersurface. The unit normal $n_\Om$ always points out of $\Om$ (hence into $\Om_j$ on the inner boundaries $\Gamma_j$, $j \ge 1$). In three dimensions we assume that $\Om$ is invariant under rotations about the $x_3$-axis $\calA := \{(0,0,z) : z \in \R\}$.

We consider the nonhomogeneous Dirichlet boundary value problem for the stationary incompressible Boussinesq equations:
\begin{equation}\label{eq:boussinesq}
\begin{cases}
-\nu \Delta u + (u \cdot \nabla) u + \nabla P = \theta g_0 + F & \text{in } \Om, \\
\divop u = 0 & \text{in } \Om, \\
-\kappa \Delta \theta + u \cdot \nabla \theta = Q & \text{in } \Om, \\
\Tr u = a, \quad \Tr \theta = \theta_b & \text{on } \pOm,
\end{cases}
\end{equation}
where $\nu > 0$ is the kinematic viscosity, $\kappa > 0$ is the thermal diffusivity, $u$ is the velocity field, $P$ is the kinematic pressure, $\theta$ is the temperature (or active scalar density), $g_0 \in L^3(\Om;\R^n)$ is a prescribed buoyancy vector field (the classical gravitational case being $g_0 = e_n$), $F$ is a momentum force representative, and $Q \in H^{-1}(\Om)$ is a heat source. Incompressibility and the Gauss--Green theorem impose the necessary total-flux compatibility condition on the velocity trace $a \in H^{1/2}(\pOm;\R^n)$:
\begin{equation}\label{eq:total_flux}
F_j := \int_{\Gamma_j} a \cdot n_\Om \, dS, \qquad \sum_{j=0}^N F_j = 0.
\end{equation}
Leray's problem asks for finite-energy solvability under \eqref{eq:total_flux} alone, without imposing zero flux, smallness, or sign conditions on the individual component fluxes $F_j$.

\subsection{Earlier results and scope of the present work}

For the isothermal stationary Navier--Stokes equations ($g_0 = 0$), general-flux solvability under \eqref{eq:total_flux} was first established by Korobkov, Pileckas, and Russo \cite{KPR2015Annals} in bounded planar domains and three-dimensional axisymmetric domains (allowing swirl), building on their Euler-pressure and Bernoulli level-set theory \cite{KPR2013,KPR2015Pisa} and the Sobolev Morse--Sard theorem \cite{BKK2013}. In \cite{KPR2015Annals} and the monograph \cite{KPR2024Book}, the boundary is assumed to be $C^2$, with $a \in W^{3/2,2}(\pOm)$ and $F \in L^2(\Om)$. A further geometric class---periodic helically symmetric $C^2$ domains---was treated by Korobkov, Lyu, and Weng \cite{KLW2022}. Earlier results on Lipschitz domains with $H^{1/2}(\pOm)$ traces required additional restrictions such as zero componentwise fluxes, small fluxes, planar reflection symmetry, or variational conditions on $a$; see \cite{Galdi2011,KPR2024Book,KY2009}.

Recently, Zhang \cite{Zhang2026} lowered the domain and data regularity simultaneously to the natural energy endpoint ($\pOm$ Lipschitz, $a \in H^{1/2}(\pOm)$, $f \in V'$) for the stationary Navier--Stokes equations in the planar and three-dimensional axisymmetric classes. His proof combines transverse Lipschitz collars, the homogeneous Lipschitz Stokes regularity estimate of Mitrea and Wright \cite{MW2012}, an isometric extension $\Eext : V' \to H^{-1}$, and a nonlinear zero-boundary force correction to control both volume and surface force errors in the signed total-head coarea contradiction.

For the coupled stationary problem, Morimoto \cite[Theorems~2.1 and~2.2]{Morimoto2010} already treats velocity and temperature traces in $H^{1/2}$ and external forces in the corresponding energy duals. Theorem~2.1 assumes a smooth bounded planar or spatial domain and vanishing velocity flux through each boundary component. Theorem~2.2 requires only zero total flux in a planar reflection-symmetric setting, with each boundary component meeting the reflection axis, compatible symmetry of the data, and a symmetric constant gravity vector. Theorem~\ref{thm:main} below uses the same energy-level trace and forcing spaces. It imposes zero total flux in planar Lipschitz domains without a reflection hypothesis and in three-dimensional axisymmetric Lipschitz domains with axisymmetric data, allowing swirl. The buoyancy field may vary in space and belongs to $L^3(\Om;\R^n)$.

The present paper extends this low-regularity general-flux existence theory to the thermally coupled stationary Boussinesq system \eqref{eq:boussinesq} at the sharp energy-dual endpoint
\[
\pOm \text{ Lipschitz}, \quad a \in H^{1/2}(\pOm;\R^n), \quad \theta_b \in H^{1/2}(\pOm), \quad f \in V', \quad Q \in H^{-1}(\Om), \quad g_0 \in L^3(\Om;\R^n).
\]
The analysis combines a thermal estimate with the axisymmetric Euler geometry used in the momentum argument.
\begin{enumerate}
\item \emph{Absence of an $L^\infty$ maximum principle.} When $\theta_b \in H^{1/2}(\pOm)$ is not assumed bounded and $Q \in H^{-1}(\Om)$ is a general energy-dual distribution, neither the classical maximum principle nor Stampacchia truncation applies. The direct energy estimate for the temperature equation yields only linear growth $\|\theta_k\|_{H^1(\Om)} \le C_1 + C_2 J_k$ along a hypothetical velocity blow-up sequence with Dirichlet norm $J_k \to \infty$. A purely linear bound makes the rescaled buoyancy $g_k^{\mathrm{buoy}} = (\lambda_k J_k^2)^{-1} \theta_k g_{0,k}$ only $O(\mu_k)$, which fails to vanish in the volume error $\mu_k^{-1}\int_D g_k^{\mathrm{buoy}} \cdot w_k \, dx$. We overcome this obstacle in Section~3 (Theorem~\ref{thm:buoyancy_vanish}) by proving that the rescaled temperature fluctuation $\widetilde{\vartheta}_k = J_k^{-1}(\theta_k - \Theta)$ satisfies $v \cdot \nabla \widetilde{\vartheta} = 0$ a.e., which forces strong decay $\|\nabla \widetilde{\vartheta}_k\|_2 \to 0$ and hence $\|\theta_k\|_{H^1(\Om)} = o(J_k)$.
\item \emph{Axisymmetric Euler geometry.} Condition~(SO) in \cite{KPR2015Pisa} allows Lipschitz boundaries. Their Section~3 obtains equality of the Euler pressure traces on axis-intersecting components in Theorem~3.3. Section~2 below verifies meridional generator connectedness using Zhang's local graph lemma and assembles the pressure argument for the present setting. It uses Zhang's Lipschitz collar argument for componentwise constancy and applies the Pisa pressure theorem through a smooth auxiliary continuation.
\end{enumerate}

\subsection{Functional setting, symmetries, and main theorem}

Following \cite{Zhang2026}, we set
\begin{equation}\label{eq:spaces}
\begin{aligned}
H &= H^1_0(\Om;\R^n), \qquad \|\varphi\|_H = \|\nabla \varphi\|_2, \\
V &= \{\varphi \in H : \divop \varphi = 0\}, \qquad H^{-1} = H', \qquad V' = (V)', \\
L^2_0(\Om) &= \Big\{q \in L^2(\Om) : \int_\Om q \, dx = 0\Big\}.
\end{aligned}
\end{equation}
For scalar fields we write $H^1_0(\Om) = H^1_0(\Om;\R)$ and $H^{-1}(\Om) = (H^1_0(\Om))'$. By \cite[Lemma~1.2 and Proposition~1.3]{Zhang2026}, there exists a canonical linear isometry $\Eext : V' \to H^{-1}$ satisfying $(\Eext f)|_V = f$ and $\|\Eext f\|_{H^{-1}} = \|f\|_{V'}$ that commutes with every orthogonal symmetry of $\Om$, and restriction induces the isometric identification $V' \cong H^{-1} / \nabla L^2_0(\Om)$.

For an orthogonal transformation $R$ preserving $\Om$, write $(\rho_R \varphi)(x) = R\varphi(R^{-1}x)$ for vector fields and $(\tau_R \phi)(x) = \phi(R^{-1}x)$ for scalar fields. In three dimensions let $G = \mathrm{SO}(2)$ denote the group of rotations about the $x_3$-axis; for the no-swirl assertion $G$ is enlarged to $\mathrm{O}(2)$ by adjoining reflection in a plane containing $\calA$. The symmetry hypotheses on the data are
\begin{equation}\label{eq:symmetry}
\begin{aligned}
\rho_R a &= a, \qquad \tau_R \theta_b = \theta_b, \qquad \rho_R g_0 = g_0, \\
\langle f, \rho_R \eta \rangle &= \langle f, \eta \rangle \quad (\eta \in V), \qquad \langle Q, \tau_R \phi \rangle = \langle Q, \phi \rangle \quad (\phi \in H^1_0(\Om)),
\end{aligned}
\end{equation}
for all $R \in G$. Notice that the vertical gravitational vector $g_0 = e_3$ is invariant under the full group $\mathrm{O}(2)$.

\begin{theorem}[Energy-trace and dual-data solvability for the stationary Boussinesq system]\label{thm:main}
Let $\Om \subset \R^n$ satisfy \eqref{eq:domain}. Assume either $n = 2$, or $n = 3$ with $\Om$ invariant under rotations about the $x_3$-axis and the data satisfying \eqref{eq:symmetry}. Given
\begin{gather*}
\nu > 0, \qquad \kappa > 0, \qquad a \in H^{1/2}(\pOm;\R^n), \qquad \theta_b \in H^{1/2}(\pOm), \\
f \in V', \qquad Q \in H^{-1}(\Om), \qquad g_0 \in L^3(\Om;\R^n),
\end{gather*}
with $a$ satisfying \eqref{eq:total_flux}, there exists a weak solution $(u, \theta) \in H^1(\Om;\R^n) \times H^1(\Om)$ with $\divop u = 0$, $\Tr u = a$, and $\Tr \theta = \theta_b$ such that
\begin{align}
\nu \int_\Om \nabla u : \nabla \eta - \int_\Om (u \otimes u) : \nabla \eta &= \int_\Om \theta g_0 \cdot \eta + \langle f, \eta \rangle \qquad (\eta \in V), \label{eq:weak_u}\\
\kappa \int_\Om \nabla \theta \cdot \nabla \phi + \int_\Om (u \cdot \nabla \theta) \phi &= \langle Q, \phi \rangle \qquad (\phi \in H^1_0(\Om)). \label{eq:weak_theta}
\end{align}
In three dimensions, $(u, \theta)$ can be chosen axisymmetric, and $u$ can be chosen without swirl under the additional reflection invariance.

Moreover, for every extension $F \in H^{-1}$ with $F|_V = f$, there exists a unique associated mean-zero pressure $P_F \in L^2_0(\Om)$ satisfying
\begin{equation}\label{eq:weak_P}
\nu \int_\Om \nabla u : \nabla \varphi - \int_\Om (u \otimes u) : \nabla \varphi - \int_\Om P_F \divop \varphi = \int_\Om \theta g_0 \cdot \varphi + \langle F, \varphi \rangle \qquad (\varphi \in H),
\end{equation}
together with the estimate
\begin{equation}\label{eq:P_est}
\|P_F\|_2 \le C_\Om\Big(\nu \|\nabla u\|_2 + \|u\|_4^2 + \|g_0\|_3 \|\theta\|_6 + \|F\|_{H^{-1}}\Big).
\end{equation}
\end{theorem}

\begin{proposition}[Sharpness of the energy-dual endpoint]\label{prop:sharp}
For any finite-energy solution $(u, \theta) \in H^1(\Om;\R^n) \times H^1(\Om)$ of \eqref{eq:weak_u}--\eqref{eq:weak_theta} with $g_0 \in L^3(\Om;\R^n)$ in dimensions $n \in \{2,3\}$, the Sobolev embedding $H^1(\Om) \hookrightarrow L^6(\Om)$ and H\"older's inequality yield
\[
|\langle f, \eta \rangle| \le \big(\nu \|\nabla u\|_2 + C_\Om \|u\|_{H^1}^2 + C_\Om \|g_0\|_3 \|\theta\|_{H^1}\big)\|\nabla \eta\|_2 \qquad (\eta \in V),
\]
\[
|\langle Q, \phi \rangle| \le \big(\kappa \|\nabla \theta\|_2 + C_\Om \|u\|_{H^1}\|\nabla \theta\|_2\big)\|\nabla \phi\|_2 \qquad (\phi \in H^1_0(\Om)).
\]
Hence $f \in V'$ and $Q \in H^{-1}(\Om)$ are the exact natural dual spaces for finite-energy weak solutions.
\end{proposition}

\section{Axisymmetric Lipschitz geometry and axial Euler pressure constancy}

This section records the meridional connectedness and Euler pressure properties used in the axisymmetric reduction. We use Zhang's local axial graph lemma and Lipschitz collar argument \cite{Zhang2026} and apply the pressure theorem of Korobkov, Pileckas, and Russo \cite[Theorem~3.3]{KPR2015Pisa} via an auxiliary continuation. The hypotheses of that theorem refer to condition~(SO), which allows Lipschitz boundaries. Throughout this section $\Om \subset \R^3$ is a bounded connected axisymmetric Lipschitz domain satisfying \eqref{eq:domain}, and for each boundary component $\Gamma_j$ ($0 \le j \le N$) we denote its meridional generator in the open half-plane $\{r > 0\}$ by
\[
\gamma_j := \{(r, z) \in (0,\infty) \times \R : (r, 0, z) \in \Gamma_j\}.
\]

\begin{lemma}[Connectedness of meridional generators]\label{lem:meridional_connected}
Under \eqref{eq:domain} and rotational symmetry about $\calA$, the meridional generator $\gamma_j$ of every boundary component $\Gamma_j$ ($0 \le j \le N$) is connected.
\end{lemma}

\begin{proof}
Let $\Pi : \R^3 \setminus \calA \to (0,\infty) \times \R$, $\Pi(x_1,x_2,x_3) = (\sqrt{x_1^2+x_2^2}, x_3)$, be the continuous cylindrical projection. If $\Gamma_j \cap \calA = \varnothing$, then $\gamma_j = \Pi(\Gamma_j)$ is connected as the continuous image of the connected set $\Gamma_j$.

Assume now that $\Gamma_j \cap \calA \ne \varnothing$. By the local graph argument of \cite[Lemma~5.4]{Zhang2026} (which uses only rotational symmetry and the Lipschitz boundary condition, with no Euler-equation input), in a small ball around each contact point $P \in \Gamma_j \cap \calA$, the surface $\Gamma_j$ is represented by a Lipschitz graph $z = \varphi(r)$ for $0 \le r \le \delta$. Consequently:
\begin{enumerate}
\item $\Gamma_j \cap \calA$ is a finite set $\{P_1, \dots, P_m\}$ by compactness;
\item each $P_\ell$ has an open neighborhood $U_\ell \subset \Gamma_j$ homeomorphic to the open unit disk $\mathbb{D}^2 \subset \R^2$, whose boundary circle $\partial U_\ell \subset \Gamma_j \setminus \calA$ is connected.
\end{enumerate}
Since $\Gamma_j$ is a connected topological $2$-manifold, it is path-connected. Fix any $p, q \in \Gamma_j \setminus \calA$ and choose pairwise disjoint disk neighborhoods $U_\ell \ni P_\ell$ avoiding $p$ and $q$. Let $\alpha : [0,1] \to \Gamma_j$ be a continuous path from $p$ to $q$. For each $\ell$ such that $\alpha$ enters $U_\ell$, set $t_\ell^- := \inf\{t : \alpha(t) \in \partial U_\ell\}$ and $t_\ell^+ := \sup\{t : \alpha(t) \in \partial U_\ell\}$, and replace $\alpha|_{[t_\ell^-, t_\ell^+]}$ by a continuous arc in the connected circle $\partial U_\ell$. After finitely many replacements we obtain a path from $p$ to $q$ lying entirely in $\Gamma_j \setminus \calA$. Thus $\Gamma_j \setminus \calA$ is connected, and hence so is $\gamma_j = \Pi(\Gamma_j \setminus \calA)$.
\end{proof}

\begin{theorem}[Axial Euler pressure constancy]\label{thm:axial_pressure}
Let $\Om \subset \R^3$ be a bounded connected axisymmetric Lipschitz domain satisfying \eqref{eq:domain}, and let $(v, p) \in H^1_0(\Om;\R^3) \times W^{1,3/2}(\Om)$ be an axisymmetric weak solution of the stationary Euler equations $\divop v = 0$, $(v \cdot \nabla)v + \nabla p = 0$ in $\Om$. Then there exist constants $p_0, \dots, p_N \in \R$ such that $\Tr_{\Gamma_j} p = p_j$ $\calH^2$-a.e.\ on $\Gamma_j$ ($0 \le j \le N$), and all boundary components $\Gamma_j$ intersecting the symmetry axis $\calA$ share the same constant $p_{\mathrm{ax}}$.
\end{theorem}

\begin{proof}
We first use the Lipschitz collar argument to obtain constant traces on each boundary component. We then extend the Euler pair to an auxiliary domain and apply \cite[Theorem~3.3]{KPR2015Pisa}.

\emph{Step 1 (Componentwise constancy on Lipschitz boundaries).} By the zero-trace Hardy inequality on the bounded Lipschitz domain $\Om$ and the transverse Lipschitz collar of \cite[Lemma~4.1]{Zhang2026}, the first part of \cite[Lemma~5.1]{Zhang2026} gives $\int_\Om |\nabla p|/d \, dx \le C_\Om \|\nabla v\|_2^2$ and hence $\Tr_{\Gamma_j} p = p_j \in \R$ $\calH^2$-a.e.\ on each $\Gamma_j$. This step uses only the Lipschitz boundary of $\Om$.

\emph{Step 2 (Axial graph geometry and smooth auxiliary continuation).} If at most one boundary component meets $\calA$, Step~1 already gives the conclusion. In the remaining case, by the purely geometric local graph representation \cite[Lemma~5.4]{Zhang2026}, each axis-meeting boundary point has a neighborhood in which $\pOm$ is given by $z = \varphi_\ell(r)$. Hence every axis-meeting hole $\Om_j$ ($j \ge 1$, $\Gamma_j \cap \calA \ne \varnothing$) contains an open axial interval $I_j \subset \Om_j \cap \calA$. Moreover, $\Gamma_0 \cap \calA \ne \varnothing$ whenever $\overline{\Om} \cap \calA \ne \varnothing$, since the extremal axial contact heights belong to the outer boundary $\Gamma_0$.

Extend $v$ by zero to $\widetilde{v} \in H^1(\R^3;\R^3)$, and extend $p$ by the constant $p_j$ in each hole $\Om_j$ ($1 \le j \le N$) and by $p_0$ in $\R^3 \setminus \overline{\Om}_0$, denoting the result by $\widetilde{p}$. By Step~1 and Sobolev gluing across Lipschitz graphs, $\widetilde{p} \in W^{1,3/2}_{\mathrm{loc}}(\R^3)$ with $\nabla \widetilde{p} = \mathbf{1}_\Om \nabla p$, and $(\widetilde{v}, \widetilde{p})$ solves the axisymmetric stationary Euler equations distributionally in $\R^3$. Inside each axis-meeting hole $\Om_j$ choose a small closed ball $\overline{B}_j \subset \Om_j$ centered at an interior point of $I_j$; inside each off-axis hole $\Om_j$ choose a smooth closed solid torus $\overline{T}_j \subset \Om_j$ invariant under rotations about $\calA$; and enclose $\overline{\Om}$ in a large axis-centered open ball $B_R$. Define the smooth bounded connected axisymmetric domain
\[
\Om^{\mathrm{aux}} := B_R \setminus \Big(\bigcup_{\Gamma_j \cap \calA \ne \varnothing,\, j \ge 1} \overline{B}_j \;\cup\; \bigcup_{\Gamma_j \cap \calA = \varnothing,\, j \ge 1} \overline{T}_j\Big).
\]
Then $\partial\Om^{\mathrm{aux}} \in C^\infty$, $\overline{\Om} \subset \Om^{\mathrm{aux}}$, and in a neighborhood of each boundary component of $\Om^{\mathrm{aux}}$ we have $\widetilde{v} \equiv 0$ and $\widetilde{p} \equiv p_j$. Furthermore, the axis-intersecting boundary components of $\Om^{\mathrm{aux}}$ (namely $\partial B_R$ and the spheres $\partial B_j$) are in exact one-to-one correspondence with the axis-intersecting boundary components of $\Om$.

\emph{Step 3 (Application of the axial pressure theorem on the auxiliary domain).} The pair $(\widetilde{v}, \widetilde{p}) \in H^1_0(\Om^{\mathrm{aux}};\R^3) \times W^{1,3/2}(\Om^{\mathrm{aux}})$ satisfies all hypotheses of \cite[Theorem~3.3]{KPR2015Pisa} on the $C^\infty$ axisymmetric domain $\Om^{\mathrm{aux}}$. Consequently, $\widetilde{p}$ takes the same constant value on all axis-intersecting components of $\partial\Om^{\mathrm{aux}}$. By the correspondence in Step~2, $p_j = p_0 =: p_{\mathrm{ax}}$ for every component $\Gamma_j$ meeting $\calA$.
\end{proof}

\section{Variational temperature solver and sublinear thermal-energy decay}

Let $\Theta \in H^1(\Om)$ be the harmonic extension of $\theta_b \in H^{1/2}(\pOm)$, satisfying
\begin{equation}\label{eq:harmonic_lift}
-\Delta \Theta = 0 \quad \text{in } \Om, \qquad \Tr \Theta = \theta_b \quad \text{on } \pOm, \qquad \|\Theta\|_{H^1(\Om)} \le C_\Om \|\theta_b\|_{H^{1/2}(\pOm)}.
\end{equation}
By uniqueness of harmonic extensions, $\tau_R \Theta = \Theta$ whenever $\tau_R \theta_b = \theta_b$ for $R \in G$. For any $u \in H^1(\Om;\R^n)$ with $\divop u = 0$, and any $\psi \in H^1(\Om)$, $\phi \in H^1_0(\Om)$, density and the embedding $H^1(\Om) \hookrightarrow L^4(\Om)$ ($n = 2, 3$) yield the skew-symmetry identities
\begin{equation}\label{eq:advection_skew}
\int_\Om (u \cdot \nabla \psi) \phi \, dx = -\int_\Om (u \cdot \nabla \phi) \psi \, dx, \qquad \int_\Om (u \cdot \nabla \phi) \phi \, dx = 0.
\end{equation}

\subsection{Existence, symmetry, and continuity of the convection-diffusion solver}

\begin{lemma}[Variational temperature solver]\label{lem:temp_solver}
Fix $\kappa > 0$, $\theta_b \in H^{1/2}(\pOm)$, $Q \in H^{-1}(\Om)$, and $\lambda \in [0,1]$. For every $u \in H^1(\Om;\R^n)$ with $\divop u = 0$, there exists a unique $\vartheta = \mathcal{S}_\lambda(u) \in H^1_0(\Om)$ such that $\theta = \Theta + \vartheta$ satisfies
\begin{equation}\label{eq:temp_lambda}
\kappa \int_\Om \nabla \theta \cdot \nabla \phi + \lambda \int_\Om (u \cdot \nabla \theta) \phi = \langle Q, \phi \rangle \qquad (\phi \in H^1_0(\Om)).
\end{equation}
Moreover:
\begin{enumerate}
\item \emph{(Linear energy bound)} There is a constant $C_\Om > 0$ depending only on $\Om$ such that
\begin{equation}\label{eq:temp_linear_bound}
\|\nabla \vartheta\|_2 \le \frac{1}{\kappa}\|Q\|_{H^{-1}} + \|\nabla \Theta\|_2 + \frac{C_\Om}{\kappa} \|u\|_4 \|\Theta\|_4.
\end{equation}
\item \emph{(Symmetry)} In three dimensions, if $\rho_R u = u$, $\tau_R \theta_b = \theta_b$, and $\langle Q, \tau_R \phi \rangle = \langle Q, \phi \rangle$ for all $R \in G$, then $\tau_R \vartheta = \vartheta$.
\item \emph{(Strong continuity)} If $(u_m, \lambda_m, Q_m) \to (u, \lambda, Q)$ in $H^1(\Om;\R^n) \times [0,1] \times H^{-1}(\Om)$, then the corresponding solutions satisfy $\vartheta_m \to \vartheta$ strongly in $H^1_0(\Om)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Substituting $\theta = \Theta + \vartheta$ into \eqref{eq:temp_lambda} and applying \eqref{eq:advection_skew} to $-\lambda \int_\Om (u \cdot \nabla \Theta)\phi$ gives the equivalent problem
\begin{equation}\label{eq:vartheta_weak}
a_{u,\lambda}(\vartheta, \phi) := \kappa(\nabla\vartheta, \nabla\phi) + \lambda \int_\Om (u \cdot \nabla \vartheta)\phi = \langle Q, \phi \rangle - \kappa(\nabla\Theta, \nabla\phi) + \lambda \int_\Om (u \cdot \nabla \phi)\Theta
\end{equation}
for all $\phi \in H^1_0(\Om)$. The bilinear form $a_{u,\lambda}$ is bounded on $H^1_0(\Om)$ since $H^1 \hookrightarrow L^4$, and coercive by \eqref{eq:advection_skew}: $a_{u,\lambda}(\vartheta,\vartheta) = \kappa \|\nabla \vartheta\|_2^2$. The right-hand side defines a continuous functional on $H^1_0(\Om)$ of norm at most $\|Q\|_{H^{-1}} + \kappa\|\nabla\Theta\|_2 + \|u\|_4 \|\Theta\|_4$. Lax--Milgram yields a unique $\vartheta \in H^1_0(\Om)$, and testing with $\phi = \vartheta$ gives \eqref{eq:temp_linear_bound}. Symmetry follows directly from uniqueness.

For strong continuity, put $d_m = \vartheta_m - \vartheta \in H^1_0(\Om)$. Subtracting the equations for $\vartheta_m$ and $\vartheta$, testing with $d_m$, and using $\int_\Om (u_m \cdot \nabla d_m)d_m = 0$ together with \eqref{eq:advection_skew}, we obtain
\[
\kappa \|\nabla d_m\|_2^2 = \langle Q_m - Q, d_m \rangle + \int_\Om \big((\lambda_m u_m - \lambda u) \cdot \nabla d_m\big)(\Theta + \vartheta) \, dx.
\]
H\"older's inequality and division by $\|\nabla d_m\|_2$ yield
\[
\kappa \|\nabla d_m\|_2 \le \|Q_m - Q\|_{H^{-1}} + \|\lambda_m u_m - \lambda u\|_4 \|\Theta + \vartheta\|_4 \longrightarrow 0. \qedhere
\]
\end{proof}

\subsection{The buoyancy vanishing lemma}

\begin{theorem}[Sublinear thermal-energy decay]\label{thm:buoyancy_vanish}
Let $\Om \subset \R^n$ ($n=2,3$) be a bounded Lipschitz domain, and fix $\kappa > 0$ and $\theta_b \in H^{1/2}(\pOm)$ with harmonic lift $\Theta \in H^1(\Om)$. Let $\{(U_k, \theta_k, \lambda_k, Q_k)\}_{k=1}^\infty$ satisfy:
\begin{enumerate}
\item $U_k \in H^1(\Om;\R^n)$ with $\divop U_k = 0$, and there exist $J_k \to \infty$ and $v \in V$ such that $u_k := J_k^{-1} U_k$ satisfies
\[
u_k \rightharpoonup v \quad \text{in } H^1(\Om;\R^n), \qquad u_k \to v \quad \text{in } L^4(\Om;\R^n);
\]
\item $\lambda_k \in [0,1]$ and $\lambda_k \to \lambda_0 > 0$;
\item $\sup_k \|Q_k\|_{H^{-1}(\Om)} < \infty$;
\item $\theta_k = \Theta + \vartheta_k$ ($\vartheta_k \in H^1_0(\Om)$) solves \eqref{eq:temp_lambda} for $(U_k, \lambda_k, Q_k)$.
\end{enumerate}
Then the rescaled fluctuation $\widetilde{\vartheta}_k := J_k^{-1}\vartheta_k$ satisfies
\begin{equation}\label{eq:sublinear_decay}
\lim_{k \to \infty} \|\nabla \widetilde{\vartheta}_k\|_{L^2(\Om)} = 0, \qquad \text{and hence} \qquad \lim_{k \to \infty} \frac{\|\theta_k\|_{H^1(\Om)}}{J_k} = 0.
\end{equation}
Consequently, if $\{g_{0,k}\}$ is bounded in $L^3(\Om;\R^n)$, then with $\mu_k = \nu / (\lambda_k J_k)$ and $g_k^{\mathrm{buoy}} := (\lambda_k J_k^2)^{-1} \theta_k g_{0,k}$ we have
\begin{equation}\label{eq:buoyancy_limits}
\lim_{k \to \infty} \mu_k^{-1} \|g_k^{\mathrm{buoy}}\|_{L^{3/2}(\Om)} = 0, \qquad \lim_{k \to \infty} \|g_k^{\mathrm{buoy}}\|_{L^2(\Om)} = 0.
\end{equation}
If in addition $\{g_{0,k}\}$ is bounded in $W^{1,3}(\Om;\R^n) \cap L^\infty(\Om;\R^n)$, then $\|g_k^{\mathrm{buoy}}\|_{H^1(\Om)} = o(\mu_k)$.
\end{theorem}

\begin{proof}
Dividing \eqref{eq:temp_linear_bound} by $J_k$ and using $\sup_k \|u_k\|_4 < \infty$ shows that $\sup_k \|\nabla \widetilde{\vartheta}_k\|_2 < \infty$. Take any subsequence of $\{\widetilde{\vartheta}_k\}$ (not relabelled). By reflexivity of $H^1_0(\Om)$ and the compact embedding $H^1_0(\Om) \Subset L^4(\Om)$, a further subsequence satisfies
\begin{equation}\label{eq:vartheta_conv}
\widetilde{\vartheta}_k \rightharpoonup \widetilde{\vartheta} \quad \text{in } H^1_0(\Om), \qquad \widetilde{\vartheta}_k \to \widetilde{\vartheta} \quad \text{in } L^4(\Om).
\end{equation}

\emph{Step 1 (Limiting transport identity).} Fix $\phi \in C^\infty_c(\Om)$. Rewriting $\int_\Om (U_k \cdot \nabla \vartheta_k)\phi = -\int_\Om (U_k \cdot \nabla \phi)\vartheta_k$ via \eqref{eq:advection_skew} and dividing \eqref{eq:vartheta_weak} by $J_k^2$, we obtain
\[
\frac{\kappa}{J_k}(\nabla \widetilde{\vartheta}_k, \nabla \phi) - \lambda_k \int_\Om (u_k \cdot \nabla \phi)\widetilde{\vartheta}_k \, dx = \frac{1}{J_k^2}\langle Q_k, \phi \rangle - \frac{\kappa}{J_k^2}(\nabla\Theta, \nabla\phi) + \frac{\lambda_k}{J_k}\int_\Om (u_k \cdot \nabla \phi)\Theta \, dx.
\]
As $k \to \infty$, all terms carrying negative powers of $J_k$ vanish, while $u_k \widetilde{\vartheta}_k \to v \widetilde{\vartheta}$ strongly in $L^2(\Om;\R^n)$. Since $\lambda_0 > 0$, we obtain $\int_\Om (v \cdot \nabla \phi)\widetilde{\vartheta} \, dx = 0$ for every $\phi \in C^\infty_c(\Om)$. Integrating by parts via \eqref{eq:advection_skew} yields $\int_\Om (v \cdot \nabla \widetilde{\vartheta})\phi \, dx = 0$ for all $\phi \in C^\infty_c(\Om)$. Because $v \cdot \nabla \widetilde{\vartheta} \in L^{4/3}(\Om)$, it follows that
\begin{equation}\label{eq:transport_zero}
v \cdot \nabla \widetilde{\vartheta} = 0 \qquad \text{a.e.\ in } \Om.
\end{equation}

\emph{Step 2 (Decay of the rescaled thermal energy).} Testing \eqref{eq:vartheta_weak} with $\phi = \vartheta_k$ and dividing by $J_k^2$ gives
\begin{equation}\label{eq:rescaled_temp_energy}
\kappa \|\nabla \widetilde{\vartheta}_k\|_2^2 = \frac{1}{J_k}\langle Q_k, \widetilde{\vartheta}_k \rangle - \frac{\kappa}{J_k}(\nabla\Theta, \nabla\widetilde{\vartheta}_k) + \lambda_k \int_\Om (u_k \cdot \nabla \widetilde{\vartheta}_k)\Theta \, dx.
\end{equation}
The first two terms on the right-hand side are $O(J_k^{-1}) \to 0$. For the third term, strong $L^4$ convergence $u_k \to v$ and $\Theta \in L^4(\Om)$ imply
\[
\|u_k \Theta - v \Theta\|_{L^2(\Om)} \le \|u_k - v\|_{L^4(\Om)}\|\Theta\|_{L^4(\Om)} \longrightarrow 0.
\]
Pairing strong $L^2$ convergence $u_k \Theta \to v \Theta$ with weak $L^2$ convergence $\nabla \widetilde{\vartheta}_k \rightharpoonup \nabla \widetilde{\vartheta}$ and using \eqref{eq:transport_zero}, we find
\[
\lim_{k \to \infty} \int_\Om (u_k \cdot \nabla \widetilde{\vartheta}_k)\Theta \, dx = \int_\Om (v \cdot \nabla \widetilde{\vartheta})\Theta \, dx = 0.
\]
Hence $\|\nabla \widetilde{\vartheta}_k\|_2 \to 0$. Since the initial subsequence was arbitrary, the entire sequence converges to zero. By Poincar\'e's inequality, $\|\theta_k\|_{H^1}/J_k \le \|\Theta\|_{H^1}/J_k + C_\Om \|\nabla \widetilde{\vartheta}_k\|_2 \to 0$, proving \eqref{eq:sublinear_decay}.

\emph{Step 3 (Buoyancy estimates).} Using $H^1(\Om) \hookrightarrow L^6(\Om)$ and H\"older's inequality ($\frac{2}{3} = \frac{1}{3}+\frac{1}{3}$ and $\frac{1}{2} = \frac{1}{3}+\frac{1}{6}$),
\begin{align*}
\mu_k^{-1}\|g_k^{\mathrm{buoy}}\|_{L^{3/2}(\Om)} &= \frac{1}{\nu}\|\theta_k g_{0,k}\|_{L^{3/2}(\Om)} J_k^{-1} \le \frac{1}{\nu}\|g_{0,k}\|_{L^3(\Om)} \frac{\|\theta_k\|_{L^3(\Om)}}{J_k} \le C \frac{\|\theta_k\|_{H^1(\Om)}}{J_k} \longrightarrow 0, \\
\|g_k^{\mathrm{buoy}}\|_{L^2(\Om)} &\le \frac{1}{\lambda_k J_k}\|g_{0,k}\|_{L^3(\Om)}\frac{\|\theta_k\|_{L^6(\Om)}}{J_k} \le \frac{C}{\lambda_k J_k}\frac{\|\theta_k\|_{H^1(\Om)}}{J_k} = o(\mu_k) \longrightarrow 0.
\end{align*}
Finally, if $\{g_{0,k}\}$ is bounded in $W^{1,3} \cap L^\infty$, then $\|\nabla(\theta_k g_{0,k})\|_2 \le \|g_{0,k}\|_\infty \|\nabla \theta_k\|_2 + \|\nabla g_{0,k}\|_3 \|\theta_k\|_6 \le C\|\theta_k\|_{H^1}$, whence $\|g_k^{\mathrm{buoy}}\|_{H^1(\Om)} = o(\mu_k)$.
\end{proof}

\section{Existence for regular forces and smooth buoyancy fields}

We first prove an intermediate existence theorem for regular forces $F, Q$ and smooth buoyancy $g_0$, while keeping $\pOm$ Lipschitz and $a, \theta_b \in H^{1/2}(\pOm)$.

\begin{theorem}[Intermediate existence for regular data]\label{thm:regular_boussinesq}
Under the geometric, trace, and symmetry hypotheses of Theorem~\ref{thm:main}, let $F \in H^1(\Om;\R^n)$, $Q \in H^1(\Om)$, and $g_0 \in C^\infty(\overline{\Om};\R^n)$ satisfy \eqref{eq:symmetry}. Then there exists a weak solution $(u, P_F, \theta) \in H^1(\Om;\R^n) \times L^2_0(\Om) \times H^1(\Om)$ of \eqref{eq:weak_u}--\eqref{eq:weak_P} with $\Tr u = a$, $\Tr \theta = \theta_b$, and the required symmetries.
\end{theorem}

\subsection{The coupled Leray--Schauder homotopy}

Let $U \in H^1(\Om;\R^n)$ be the unique solenoidal Stokes lift of $a$ with force $F$ from \cite[Section~2.1]{Zhang2026}, satisfying $\Tr U = a$, $\divop U = 0$, and $\nu(\nabla U, \nabla \eta) = \langle F, \eta \rangle$ for all $\eta \in V$. Set $X = V$ in the plane and $X = V^G = \bigcap_{R \in G} \ker(I - \rho_R)$ in three dimensions. Write $b(v,w,z) = \sum_{i,j}\int_\Om v_j \partial_j w_i z_i \, dx$.

For $(w, \lambda) \in X \times [0,1]$, let $\theta(w,\lambda) := \Theta + \mathcal{S}_\lambda(U + w)$ be given by Lemma~\ref{lem:temp_solver}, and define $\widetilde{T}(w, \lambda) \in X$ via Riesz representation by
\begin{equation}\label{eq:coupled_homotopy}
\nu \big(\nabla \widetilde{T}(w, \lambda), \nabla \eta\big) = -\lambda b(U+w, U+w, \eta) + \lambda \int_\Om \theta(w,\lambda) g_0 \cdot \eta \, dx \qquad (\eta \in X).
\end{equation}

\begin{lemma}[Compactness and invariance of the coupled map]\label{lem:compact_map}
The map $\widetilde{T} : X \times [0,1] \to X$ is continuous and compact, with $\widetilde{T}(w, 0) = 0$. Any fixed point $w = \widetilde{T}(w, 1) \in X$ yields $(u, \theta) = (U+w, \theta(w,1))$ satisfying \eqref{eq:weak_u}--\eqref{eq:weak_theta} on all of $V \times H^1_0(\Om)$.
\end{lemma}

\begin{proof}
For $(w_i, \lambda_i) \in X \times [0,1]$, writing $y_i = U + w_i$ and $\theta_i = \theta(w_i,\lambda_i)$, integration by parts in \eqref{eq:coupled_homotopy} yields
\[
\nu \|\nabla(\widetilde{T}(w_1,\lambda_1) - \widetilde{T}(w_2,\lambda_2))\|_2 \le \|\lambda_1 y_1 \otimes y_1 - \lambda_2 y_2 \otimes y_2\|_2 + C_\Om \|g_0\|_3 \|\lambda_1 \theta_1 - \lambda_2 \theta_2\|_4.
\]
Continuity follows immediately from Lemma~\ref{lem:temp_solver}(3). If $\{(w_m, \lambda_m)\}$ is bounded in $X \times [0,1]$, then $\{\theta_m\}$ is bounded in $H^1(\Om)$ by \eqref{eq:temp_linear_bound}. By $H^1(\Om) \Subset L^4(\Om)$, a subsequence has $w_m$ and $\theta_m$ strongly convergent in $L^4(\Om)$ and $\lambda_m$ convergent in $[0,1]$, which makes $\{\widetilde{T}(w_m,\lambda_m)\}$ strongly convergent in $X$. In three dimensions, Lemma~\ref{lem:temp_solver}(2) ensures $G$-invariance of $\theta(w,\lambda)$, so Haar averaging over $G$ (as in \cite[Section~2.2]{Zhang2026}) extends the weak momentum equation from $V^G$ to all of $V$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:regular_boussinesq}}

\begin{proof}
Set $\mathcal{S} := \{w \in X : w = \widetilde{T}(w, \lambda) \text{ for some } \lambda \in [0,1]\}$. Suppose toward a contradiction that $\sup_{w \in \mathcal{S}} \|\nabla w\|_2 = \infty$, and choose $(w_k, \lambda_k)$ with $w_k = \widetilde{T}(w_k, \lambda_k)$ and $J_k := \|\nabla w_k\|_2 \to \infty$. Put $\widehat{u}_k = U + w_k$, $\theta_k = \theta(w_k, \lambda_k)$, and $v_k = J_k^{-1} w_k$ ($\|\nabla v_k\|_2 = 1$). Extract $v_k \rightharpoonup v$ in $V$, $v_k \to v$ in $L^4$, and $\lambda_k \to \lambda_0 \in [0,1]$.

Testing \eqref{eq:coupled_homotopy} with $w_k$ and dividing by $J_k^2$ gives
\[
\nu = \lambda_k b(v_k, v_k, U) + \frac{\lambda_k}{J_k} b(U, v_k, U) + \frac{\lambda_k}{J_k} \int_\Om \frac{\theta_k}{J_k} g_0 \cdot v_k \, dx.
\]
Since $\|\theta_k\|_{H^1}/J_k \le C$ by \eqref{eq:temp_linear_bound}, the last two terms are $O(J_k^{-1}) \to 0$. Passing to the limit gives $0 < \nu = \lambda_0 b(v, v, U)$, so $\lambda_0 > 0$ and $v \ne 0$.

Discarding finitely many indices so that $\lambda_k \ge \lambda_0/2$, define the normalized fields
\[
u_k = J_k^{-1}\widehat{u}_k, \qquad p_k = (\lambda_k J_k^2)^{-1} \widehat{P}_k, \qquad \mu_k = \frac{\nu}{\lambda_k J_k}, \qquad \widetilde{g}_k := \frac{F + \theta_k g_0}{\lambda_k J_k^2}.
\]
Then $-\mu_k \Delta u_k + (u_k \cdot \nabla) u_k + \nabla p_k = \widetilde{g}_k$, $\divop u_k = 0$, and $\Tr u_k = (\lambda_k \mu_k / \nu)a$. Because $u_k = v_k + J_k^{-1} U \to v$ in $L^4$ and $\lambda_k \to \lambda_0 > 0$, Theorem~\ref{thm:buoyancy_vanish} applies with $g_{0,k} \equiv g_0 \in C^\infty(\overline{\Om};\R^n)$ and yields
\begin{equation}\label{eq:reg_force_decay}
\mu_k^{-1}\|\widetilde{g}_k\|_{L^{3/2}(\Om)} \longrightarrow 0, \qquad \|\widetilde{g}_k\|_{H^1(\Om)} = o(\mu_k) \longrightarrow 0.
\end{equation}
We verify each ingredient of the collar and total-head contradiction in \cite[Sections~3--5]{Zhang2026}:
\begin{enumerate}
\item \emph{Interior regularity:} For each fixed $k$, $\widetilde{g}_k \in H^1(\Om)$, so the interior Stokes bootstrap \cite[(4.24)--(4.25)]{Zhang2026} gives $u_k \in H^3_{\mathrm{loc}}(\Om)$, $p_k \in H^2_{\mathrm{loc}}(\Om)$, and $\Phi_k = p_k + \frac{1}{2}|u_k|^2 \in H^2_{\mathrm{loc}}(\Om)$.
\item \emph{Pressure compactness:} By \eqref{eq:reg_force_decay}, $\widetilde{g}_k \to 0$ in $H^{-1}(\Om)$ and $\sup_k \|\widetilde{g}_k\|_{L^{3/2}(\Om)} < \infty$, so \cite[(3.5)--(3.7), Lemma~3.5, and Lemma~4.3]{Zhang2026} hold verbatim on all admissible boundary components.
\item \emph{Force errors in the head identity:} Uniformly over measurable subsets $D \subset \Om$ and on the selected collar surface $\Gamma_{h_k}$, \eqref{eq:reg_force_decay} gives
\begin{align*}
\left|\int_{\Gamma_{h_k}} \widetilde{g}_k \cdot n_h \, dS\right| &\le C\|\widetilde{g}_k\|_{H^1(\Om)} = o(\mu_k) \longrightarrow 0, \\
\mu_k^{-1}\left|\int_D \widetilde{g}_k \cdot u_k \, dx\right| &\le \mu_k^{-1}\|\widetilde{g}_k\|_{L^{3/2}(\Om)}\|u_k\|_{L^3(\Om)} \longrightarrow 0, \\
\left|\int_D \divop \widetilde{g}_k \, dx\right| &\le |\Om|^{1/2}\|\widetilde{g}_k\|_{H^1(\Om)} = o(\mu_k) \longrightarrow 0.
\end{align*}
\item \emph{Euler geometry and contradiction:} Together with Lemma~\ref{lem:meridional_connected} and Theorem~\ref{thm:axial_pressure}, the separating-level and coarea arguments of \cite[Section~5]{Zhang2026} exclude all three alternatives (boundary maximum, interior maximum, and axial maximum).
\end{enumerate}
Hence $M := \sup_{w \in \mathcal{S}} \|\nabla w\|_2 < \infty$. Setting $R = M + 1$, Leray--Schauder degree gives $\deg(I - \widetilde{T}(\cdot, 1), B_R, 0) = \deg(I, B_R, 0) = 1$, supplying a fixed point $w \in B_R$. Lemma~\ref{lem:compact_map} and pressure reconstruction \cite[Proposition~1.3]{Zhang2026} complete the proof.
\end{proof}

\section{Passage to energy-dual data and \texorpdfstring{$L^3$}{L3} buoyancy}

We now prove Theorem~\ref{thm:main}. Fix the data $(a, \theta_b, f, Q, g_0)$ and fix the canonical extension $F := \Eext f \in H^{-1}$ ($\|F\|_{H^{-1}} = \|f\|_{V'}$).

\subsection{Smooth approximation and nonlinear zero-boundary correction}

Choose symmetric smooth approximations:
\begin{itemize}
\item $F_k \in C^\infty_c(\Om;\R^n)$ satisfying \eqref{eq:symmetry} with $F_k \to F$ strongly in $H^{-1}$ (as in \cite[Section~7.1]{Zhang2026});
\item $Q_k \in C^\infty_c(\Om)$ satisfying \eqref{eq:symmetry} with $Q_k \to Q$ strongly in $H^{-1}(\Om)$ (obtained by approximating the Riesz representative of $Q$ in $H^1_0(\Om)$ by $C^\infty_c(\Om)$ functions, applying $-\Delta$, and averaging over $G$ in three dimensions);
\item $g_{0,k} \in C^\infty(\overline{\Om};\R^n)$ satisfying \eqref{eq:symmetry} with $g_{0,k} \to g_0$ strongly in $L^3(\Om;\R^n)$ (again averaged over $G$ in three dimensions).
\end{itemize}
For each $k$, Theorem~\ref{thm:regular_boussinesq} provides a symmetric solution $(U_k, P_k, \theta_k) \in H^1(\Om;\R^n) \times L^2_0(\Om) \times H^1(\Om)$ with data $(a, \theta_b, F_k, Q_k, g_{0,k})$.

Let $(A, \pi)$ be the homogeneous unit-viscosity Stokes lift of $a$ ($-\Delta A + \nabla \pi = 0$, $\divop A = 0$, $\Tr A = a$, $\int_\Om \pi = 0$). Suppose, after extraction, that $J_k := \|\nabla(U_k - A)\|_2 \to \infty$. Put $v_k = (U_k - A)/J_k$ and $\mu_k = \nu / J_k \to 0$, and extract $v_k \rightharpoonup v$ in $V$, $v_k \to v$ in $L^4$. Testing the momentum equation for $U_k$ with $U_k - A$ and dividing by $J_k^2$ gives
\[
\nu = -b(v_k, A, v_k) - J_k^{-1} b(A, A, v_k) + J_k^{-1}\big(\langle F_k, v_k \rangle - \nu(\nabla A, \nabla v_k)\big) + \frac{1}{J_k}\int_\Om \frac{\theta_k}{J_k} g_{0,k} \cdot v_k \, dx.
\]
By Lemma~\ref{lem:temp_solver}(1), $\|\theta_k\|_{H^1}/J_k \le C$, so the last term is $O(J_k^{-1}) \to 0$. Hence
\begin{equation}\label{eq:sec5_energy}
0 < \nu = b(v, v, A), \qquad v \ne 0.
\end{equation}

Relabel the extracted sequence so that $F_k \to F$ still holds, set $M_m = \max_{1 \le j \le m} \|F_j\|_\infty$, and define as in \cite[Section~7.2]{Zhang2026}
\[
m(k) := \max\{m \le k : M_m \le \sqrt{J_k}\}, \qquad s_k := F_{m(k)}, \qquad \rho_k := F_k - s_k.
\]
Then $J_k^{-1}\|s_k\|_\infty \le J_k^{-1/2} \to 0$ and $\|\rho_k\|_{H^{-1}} \to 0$. For large $k$, solve the zero-boundary Navier--Stokes problem for the unique small fixed point $(B_k, \beta_k) \in V \times L^2_0(\Om)$:
\begin{equation}\label{eq:Bk_eq}
-\nu \Delta B_k + (B_k \cdot \nabla) B_k + \nabla \beta_k = \rho_k, \qquad \|\nabla B_k\|_2 \le \nu^{-1}\|\rho_k\|_{H^{-1}} \longrightarrow 0.
\end{equation}
Define the corrected normalized velocity and pressure $w_k := (U_k - B_k)/J_k$ and $p_k := (P_k - \beta_k)/J_k^2$. Subtracting \eqref{eq:Bk_eq} from the equation for $U_k$ and dividing by $J_k^2$ cancels $(B_k \cdot \nabla)B_k$ exactly and yields
\begin{equation}\label{eq:wk_eq}
-\mu_k \Delta w_k + (w_k \cdot \nabla) w_k + \nabla p_k = e_k^{\mathrm{eff}}, \qquad \divop w_k = 0, \qquad \Tr w_k = J_k^{-1} a,
\end{equation}
with the \emph{joint effective force}
\begin{equation}\label{eq:ek_eff}
e_k^{\mathrm{eff}} := e_k + g_k^{\mathrm{buoy}}, \qquad e_k := J_k^{-2} s_k - J_k^{-1}\big((B_k \cdot \nabla)w_k + (w_k \cdot \nabla)B_k\big), \qquad g_k^{\mathrm{buoy}} := J_k^{-2}\theta_k g_{0,k}.
\end{equation}

\subsection{Joint effective force estimates and exclusion of blow-up}

\begin{lemma}[Volume and interior $L^2$ control of the joint effective force]\label{lem:ek_eff_est}
The joint effective force $e_k^{\mathrm{eff}}$ in \eqref{eq:ek_eff} satisfies:
\begin{enumerate}
\item $\displaystyle \mu_k^{-1}\|e_k^{\mathrm{eff}}\|_{L^{3/2}(\Om)} \to 0$, and hence uniformly over measurable sets $D \subset \Om$,
\begin{equation}\label{eq:vol_error_eff}
\sup_{D \subset \Om} \mu_k^{-1}\left|\int_D e_k^{\mathrm{eff}} \cdot w_k \, dx\right| \le \mu_k^{-1}\|e_k^{\mathrm{eff}}\|_{L^{3/2}(\Om)}\|w_k\|_{L^3(\Om)} \longrightarrow 0.
\end{equation}
\item For every compact set $K \Subset \Om$ in the plane, and every compact rotational layer $K \Subset \Om \cap \{r > 0\}$ in three dimensions,
\begin{equation}\label{eq:local_L2_eff}
\|e_k^{\mathrm{eff}}\|_{L^2(K)} \longrightarrow 0.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Since $U_k / J_k = v_k + A/J_k \to v$ in $L^4$, $\lambda_k \equiv 1$, and $\sup_k (\|Q_k\|_{H^{-1}} + \|g_{0,k}\|_3) < \infty$, Theorem~\ref{thm:buoyancy_vanish} yields
\begin{equation}\label{eq:buoy_both_zero}
\mu_k^{-1}\|g_k^{\mathrm{buoy}}\|_{L^{3/2}(\Om)} \longrightarrow 0, \qquad \|g_k^{\mathrm{buoy}}\|_{L^2(\Om)} \longrightarrow 0.
\end{equation}
For $e_k$, the embedding $H^1 \hookrightarrow L^6$ and \eqref{eq:Bk_eq} give $\mu_k^{-1}\|e_k\|_{L^{3/2}(\Om)} \le C_{\nu,\Om}(J_k^{-1}\|s_k\|_\infty + \|w_k\|_{H^1}\|B_k\|_{H^1}) \to 0$. Combining this with \eqref{eq:buoy_both_zero} proves (1) and \eqref{eq:vol_error_eff}.

For (2), put $Y_k = \mu_k(w_k - A/J_k) \in V$ and $q_k = p_k - (\mu_k/J_k)\pi$. Then $-\Delta Y_k + \nabla q_k = e_k^{\mathrm{eff}} - (w_k \cdot \nabla)w_k =: H_k$, with $\sup_k \|H_k\|_{3/2} < \infty$ and $H_k + \divop(v \otimes v) \to 0$ in $H^{-1}(\Om)$, so $q_k \to p$ in $L^2(\Om)$ and $\sup_k \|p_k\|_2 < \infty$. On a nested interior neighborhood $K \Subset O \Subset \Om$ (rotational and off-axis in three dimensions), unit-viscosity interior Stokes regularity yields $\|\mu_k w_k\|_{W^{2,3/2}(O)} \le C_O$. By the two-dimensional embedding $W^{2,3/2} \hookrightarrow W^{1,6} \hookrightarrow L^\infty$ (in the plane or on meridional sections), $\|\mu_k w_k\|_{L^\infty(K)} + \|\mu_k \nabla w_k\|_{L^6(K)} \le C_K$. Exactly as in \cite[Lemma~7.1]{Zhang2026}, this gives $\|e_k\|_{L^2(K)} \to 0$. Adding the global limit $\|g_k^{\mathrm{buoy}}\|_{L^2(\Om)} \to 0$ from \eqref{eq:buoy_both_zero} establishes \eqref{eq:local_L2_eff}.
\end{proof}

\begin{proposition}[Exclusion of blow-up for dual data]\label{prop:no_blowup_dual}
No subsequence satisfies $J_k = \|\nabla(U_k - A)\|_2 \to \infty$.
\end{proposition}

\begin{proof}
For each fixed $k$, smoothness of $F_k, Q_k, g_{0,k}$ and interior elliptic/Stokes bootstrapping give $U_k, B_k, \theta_k, P_k, \beta_k \in C^\infty_{\mathrm{loc}}(\Om)$. Setting $\Phi_k = p_k + \frac{1}{2}|w_k|^2$ and $\omega_k = \curl w_k$, equation \eqref{eq:wk_eq} yields the signed head identity
\begin{equation}\label{eq:signed_head_eff}
\divop(\nabla \Phi_k - e_k^{\mathrm{eff}}) = |\omega_k|^2 + \mu_k^{-1}\divop(\Phi_k w_k) - \mu_k^{-1} e_k^{\mathrm{eff}} \cdot w_k.
\end{equation}
Since $\nabla \Phi_k - e_k^{\mathrm{eff}} = w_k \times \omega_k - \mu_k \curl \omega_k$ (with a zero third component in the plane), Stokes' theorem on any closed interior collar surface $\Gamma_h$ eliminates the curl term and gives
\begin{equation}\label{eq:collar_flux_eff}
\left|\int_{\Gamma_h} (\nabla \Phi_k - e_k^{\mathrm{eff}}) \cdot n \, dS\right| \le C \int_{\Gamma_h} |w_k||\nabla w_k| \, dS.
\end{equation}
By the proof of Lemma~\ref{lem:ek_eff_est}, $p_k \to p$ in $L^2(\Om)$, $(v, p)$ solves the stationary Euler equations, and pressure compactness \cite[Lemma~3.5]{Zhang2026} holds on every admissible component. Combined with \eqref{eq:sec5_energy}, Lemma~\ref{lem:meridional_connected}, and Theorem~\ref{thm:axial_pressure}, the limiting Euler pressure has constant traces $p_j$ (equal to $p_{\mathrm{ax}}$ on axis-meeting components) satisfying $\nu = -\sum_{j=0}^N p_j F_j$, so $\max_j p_j > \min_j p_j$. Set $M = \esssup_\Om \Phi$ and $P = \max_j p_j$; then $M \ge P$, leaving three exhaustive cases:

\emph{Case 1 (Admissible boundary maximum: $M = P$, with all maximal-pressure components admissible).} Shift the pressure so that $P = 0 > \min_j p_j$. Following \cite[Sections~5.5 and~7.5]{Zhang2026}, there exist interior separating layers $L_i \Subset \Om$ (off-axis in space) with $|L_i| \to 0$, intervals $I_i = [5t_i/8, 7t_i/8]$ ($t_i \downarrow 0$), enstrophy lower bounds $c_i > 0$, and regions $D_{ik}(t, h_k)$ with $\partial D_{ik}(t, h_k) = S_{ik}(t) \sqcup \Gamma_{h_k}$ ($\Phi_k|_{S_{ik}(t)} = -t$, $\nabla\Phi_k \cdot n_D = -|\nabla\Phi_k|$, $\calH^{n-1}(S_{ik}(t)) \ge c_* > 0$). Integrating \eqref{eq:signed_head_eff} over $D_{ik}(t, h_k)$, using \eqref{eq:collar_flux_eff} and \eqref{eq:vol_error_eff}, and absorbing the collar and volume errors into $c_i$, we obtain
\[
\int_{S_{ik}(t)} |\nabla \Phi_k| \, dS \le C_F t + \int_{S_{ik}(t)} |e_k^{\mathrm{eff}}| \, dS \qquad (\text{a.e.\ } t \in I_i).
\]
Putting $X_{ik} = \int_{E_{ik}} |\nabla\Phi_k|^2 \, dx$ and $\eta_{ik} = \|e_k^{\mathrm{eff}}\|_{L^2(L_i)}$, coarea and Cauchy--Schwarz give
\[
X_{ik} \le \frac{3C_F}{16} t_i^2 + \eta_{ik}\sqrt{X_{ik}} \implies X_{ik} \le \frac{3C_F}{8} t_i^2 + \eta_{ik}^2.
\]
By Lemma~\ref{lem:ek_eff_est}(2), for each fixed $i$ we may choose $k = k(i)$ large enough that $\eta_{ik} \le t_i$. Then $c_* t_i / 4 \le \int_{E_{ik}} |\nabla\Phi_k| \, dx \le |L_i|^{1/2}\sqrt{X_{ik}} \le C |L_i|^{1/2} t_i$, contradicting $|L_i| \to 0$.

\emph{Case 2 (Interior maximum: $M > P$).} Using the compact interior regions $D_{ik}(t) \Subset \Om$ with $\partial D_{ik}(t) = S_{ik}(t)$ and $\Phi_k|_{S_{ik}(t)} = -t$, incompressibility eliminates the boundary convective flux. Integrating \eqref{eq:signed_head_eff} and applying \eqref{eq:vol_error_eff} and coarea gives, for fixed $i$ and large $k$,
\[
X_{ik} + \frac{1}{2} c_i |I_i| \le \eta_{ik}\sqrt{X_{ik}} \le X_{ik} + \frac{1}{4}\eta_{ik}^2.
\]
Letting $k \to \infty$ with $\eta_{ik} \to 0$ (Lemma~\ref{lem:ek_eff_est}(2)) contradicts $c_i |I_i| > 0$.

\emph{Case 3 (Axisymmetric boundary maximum at the axis: $n = 3$, $M = P = p_{\mathrm{ax}}$).} Shifting so that $p_0 = p_{\mathrm{ax}} = 0$, we have $\Phi \le 0$ a.e., $p_j \le 0$, and $p_{j_*} < 0$ for some inner hole $j_* \ge 1$. Applying Gauss--Green to $X = xp + (x \cdot v)v \in W^{1,3/2}(\Om)$ as in \cite[(5.55)--(5.57)]{Zhang2026} yields
\[
0 \ge \int_\Om \Big(3\Phi - \frac{1}{2}|v|^2\Big) dx = \int_\Om \divop X \, dx = -3\sum_{j=1}^N p_j |\Om_j| > 0,
\]
a contradiction.
\end{proof}

\subsection{Passage to the limit and strong convergence}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
By Proposition~\ref{prop:no_blowup_dual}, $\sup_k \|U_k\|_{H^1(\Om)} < \infty$, and therefore $\sup_k \|\theta_k\|_{H^1(\Om)} < \infty$ by Lemma~\ref{lem:temp_solver}(1). Extract a subsequence, still indexed by $k$, such that
\[
U_k \rightharpoonup u \text{ in } H^1, \quad U_k \to u \text{ in } L^4, \qquad \theta_k \rightharpoonup \theta \text{ in } H^1, \quad \theta_k \to \theta \text{ in } L^4.
\]
Then $\divop u = 0$, $\Tr u = a$, $\Tr \theta = \theta_b$, and all prescribed symmetries pass to $(u, \theta)$. Moreover, $U_k \otimes U_k \to u \otimes u$ in $L^2(\Om)$, $U_k \theta_k \to u \theta$ in $L^2(\Om)$, and for every $\eta \in V$ (using $\frac{1}{4} + \frac{1}{3} + \frac{1}{6} = \frac{3}{4} < 1$),
\begin{equation}\label{eq:buoy_strong_Vprime}
\left|\int_\Om (\theta_k g_{0,k} - \theta g_0) \cdot \eta \, dx\right| \le C\big(\|g_{0,k} - g_0\|_3 + \|\theta_k - \theta\|_4\big)\|\nabla \eta\|_2 \longrightarrow 0.
\end{equation}
Passing to the limit yields \eqref{eq:weak_u} and \eqref{eq:weak_theta}. For any extension $F' \in H^{-1}$ of $f$, \cite[Proposition~1.3]{Zhang2026} supplies the unique pressure $P_{F'} \in L^2_0(\Om)$ satisfying \eqref{eq:weak_P} and \eqref{eq:P_est}.

Finally, setting $d_k = U_k - u \in V$, $\delta_k = \theta_k - \theta \in H^1_0(\Om)$, and $T_k = U_k \otimes U_k - u \otimes u$, testing the difference of the temperature equations with $\delta_k$ (via \eqref{eq:advection_skew}) and the difference of the momentum equations with $d_k$ (via \eqref{eq:buoy_strong_Vprime}) yields
\begin{align*}
\kappa \|\nabla \delta_k\|_2 &\le \|Q_k - Q\|_{H^{-1}} + \|U_k - u\|_4 \|\theta\|_4 \longrightarrow 0, \\
\nu \|\nabla d_k\|_2 &\le \|(F_k - F)|_V\|_{V'} + \|T_k\|_2 + C\big(\|g_{0,k} - g_0\|_3 + \|\theta_k - \theta\|_4\big) \longrightarrow 0.
\end{align*}
The divergence inf--sup inequality then gives $\|P_k - P_F\|_2 \to 0$. Thus along the extracted subsequence $(U_k, P_k, \theta_k) \to (u, P_F, \theta)$ strongly in $H^1(\Om;\R^n) \times L^2_0(\Om) \times H^1(\Om)$.
\end{proof}

\section{Concluding remarks and open problems}

We conclude by noting several open problems that remain beyond the reach of the present methods:
\begin{enumerate}
\item \emph{General three-dimensional non-axisymmetric domains.} As observed in \cite{Zhang2026}, on a general two-dimensional Lipschitz boundary surface $\pOm \subset \R^3$, the Sobolev trace embedding $W^{1/3,3/2}(\pOm) \hookrightarrow L^2(\pOm)$ is critical and fails to be compact, while the two-dimensional streamfunction Kronrod-tree argument also breaks down.
\item \emph{Periodic helical Lipschitz domains.} Although the helical symmetry group acts freely (removing the singular axis and allowing collar compactness on a truncated period cylinder), the streamfunction Bernoulli property can fail in the helical setting \cite{KLW2022}. Reconciling the streamfunction-free coarea method of \cite{KLW2022} with $L^2$-only boundary head convergence on Lipschitz collars remains open.
\item \emph{Quantitative a priori bounds.} Both the regular-data continuation and the passage to dual data rely on Leray's contradiction argument, yielding non-constructive bounds on $\|u\|_{H^1}$ and $\|\theta\|_{H^1}$.
\item \emph{Active magnetic coupling and Navier-slip boundary conditions.} For the stationary MHD system with arbitrary large boundary magnetic fields, the Lorentz term $-(B \cdot \nabla)B$ disrupts the one-sided total-head maximum principle; similarly, under Navier-slip boundary conditions, $\Tr v$ need not vanish in the Euler limit, invalidating the zero-trace Hardy inequality and boundary pressure constancy.
\end{enumerate}

\end{document}